\documentclass[11pt,letterpaper]{article}
\usepackage[margin=.93in,top=.83in,bottom=.86in,headheight=14pt,headsep=12pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,booktabs,array,xcolor,microtype,fancyhdr}
\definecolor{ink}{HTML}{164958}
\usepackage[colorlinks=true,linkcolor=ink,urlcolor=ink,citecolor=ink,pdftitle={When the detector can carry the drive},pdfauthor={}]{hyperref}
\newtheorem{thm}{Theorem}\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\E}{\mathbb E}\newcommand{\Prb}{\mathbb P}\newcommand{\R}{\mathbb R}
\newcommand{\KL}{D_{\mathrm{KL}}}\newcommand{\ind}{\mathbf 1}
\newcommand{\clip}{\operatorname{clip}}\newcommand{\Var}{\operatorname{Var}}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.} }
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries When the detector can carry the drive\par}\vspace{5pt}
{\large Paid calibration for hidden dissipation in reversible tracer films}
\end{center}
\begin{abstract}
A driven tracer and an equilibrium tracer can give exactly the same movie if an unknown displacement is reassigned from the sample to the detector. We construct this ambiguity for a smooth stationary diffusion whose scalar path is itself reversible. Two independent services break it: time-linked measurements of a matched reference, and fresh films of the moving target. We give a lower confidence bound for the full sample entropy rate without estimating the detector's drift spectrum. Its coverage uses a measured bound on the probability of a joint localization error; its power is proved only for specified sources and optics. With shrinking thermal and optical noise, each service costs order $1/p$ preparations at active fraction $p$. With fixed positive Brownian positioning and thermal noise, even continuous films of bounded length require order at least $1/p^2$ on each service. Two finite exposures attain this order for the three named models, not for general entropy certification. A six-exposure design makes the distinction quantitative: on its stated model, after a separately measured equilibrium veto, it certifies at least half the true entropy rate with probability above 0.8049. Its 620,000 independent preparations and sensitivity to localization error also explain why this is not a demonstrated heat measurement.
\end{abstract}

\section{What an image can decide}
Suppose a bright spot moves clockwise for a while. Switching between clockwise and counterclockwise drives can erase the arrow of time from its entire position record. Now ask a different question: is the drive in the specimen, or in the instrument? Even infinitely many target movies do not decide this second question under additive motion with unknown law. An immobilized reference can see motion of the instrument but cannot tell whether a different specimen is driven. Both types of observation have a price.

\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.31\linewidth}>{\raggedright\arraybackslash}p{.16\linewidth}>{\raggedright\arraybackslash}p{.14\linewidth}>{\raggedright\arraybackslash}p{.29\linewidth}@{}}\toprule
Noise as $p\downarrow0$ & Linked reference films & Target films & Meaning of matching upper bound\\\midrule
Thermal and optical scales improve together & $\Theta(p^{-1})$ & $\Theta(p^{-1})$ & Honest entropy endpoint; power on chosen source\\[3pt]
Fixed thermal; noiseless positions up to a random origin & $\Theta(p^{-1})$ & $\Theta(p^{-2})$ & Three-model test only\\[3pt]
Fixed thermal and Brownian positioning floors & $\Theta(p^{-2})$ & $\Theta(p^{-2})$ & Three-model test only\\\bottomrule
\end{tabular}\end{center}
\noindent The two bills are simultaneous. More films on one arm cannot substitute for the other. Reference counts can include a paid, separate equilibrium control. These are independent stationary starts, not numbers of frames cut from a long recording.
\newpage
\section{An explicit sample--detector ambiguity}\label{sec:ambiguity}
Let the sample be a time-homogeneous smooth stationary diffusion on a compact connected torus with symmetric positive-definite mobility $M$, positive density $\pi$ and current velocity $v$, with $\nabla\cdot(\pi v)=0$. There is no common bound on dimension, coefficients or mixing time. One coordinate $x$ is a $2\pi$-periodic angle. All coordinates have fixed even reversal parity. The forward and stationary reversed generators and the rate of interest are
\[
 L_{\pm}=\pi^{-1}\nabla\cdot(\pi M\nabla)\ \pm v\cdot\nabla,
 \qquad \Sigma=\int v^\top M^{-1}v\,d\pi.
\]
For a stationary short path of duration $t$, $\KL(P_+^t\Vert P_-^t)=t\Sigma$: the drift difference is $2v$, the covariance rate is $2M$, and Girsanov's quadratic cost is one half the integral of its squared covariance-inverse norm. The initial laws agree. Compactness and ellipticity bound the coefficients for each model. No thermal-reservoir conversion is being made; $\Sigma$ is in nats per unit time, not joules. Unseen independent cycles can increase the true rate without changing a single visible reading.

For the example take $z\in\R/\mathbb Z$, independent Brownian drivers, uniform stationary start and
\begin{equation}\label{shear}
 dx=b(z)\,ds+\sqrt{2D}\,dB_s,\qquad dz=\sqrt{2\gamma}\,dB'_s .
\end{equation}
Let $b_0$ equal $+1$ and $-1$ respectively on half-translated strips of length $p/2$ and zero elsewhere ($0<p\le .1$). Smooth it by a symmetric nonnegative unit-mass mollifier supported within $w<p/8$. Uniformity follows by divergence-free flux. Half-translation of $z$ changes $b$ to $-b$ without changing $x$, so the entire scalar film of \eqref{shear} is reversible, at every positive $w,\gamma,D$. The two constant cores have total width $p-4w$ after trimming $w$ from each strip end. Charging the full $2w$ transition width at each of four interfaces gives the conservative lower bound below. Jensen gives the upper bound.
\begin{equation}\label{rate}
 (p-8w)/D \ \le\ \Sigma_H=D^{-1}\int_0^1 b(z)^2\,dz\ \le\ p/D .
\end{equation}
Write $A_s=\int_{-T}^s b(z_u)du$ for a fresh drive on a film of length $H_0=2T$. Under a shared baseline detector motion $U$ independent of the sample, consider three models:
\begin{center}\small\begin{tabular}{@{}llll@{}}\toprule
 & Physical sample & Detector adds & Sample entropy\\\midrule
$H$ & driven, as in \eqref{shear} & $U$ & \eqref{rate}\\
$G$ & equilibrium Brownian $D$ & $U+A'$, independent copy of $A$ & $0$\\
$N$ & equilibrium Brownian $D$ & $U$ & $0$\\\bottomrule\end{tabular}\end{center}
Additional equal post-read channels are allowed. In $H$ and $G$ the combined target path is the sum of exactly the same three independent inputs in law: initial-position Brownian motion, $A$ and $U$. No target-only observation kernel of that sum separates them. This impossibility survives nonlinear readout, but our positive theorem does not. In $H$ and $N$, in contrast, reference data agree while targets may differ. The two equilibrium opponents play different roles; the entropy of an apparatus producing $A'$ is not assigned to the sample.

\lead{A bound for whole windows} Couple the sample to a frozen $b_0(z_{-T})$. Given the lifted selector increments, the measure of starts whose path comes within $w$ of any of four interfaces is at most $4(2w+\mathrm{range})$. Brownian reflection gives mean range $4\sqrt{\gamma H_0/\pi}$. Thus the entire drift agrees with the frozen one except on probability at most
\begin{equation}\label{eta}
 \eta=8w+16\sqrt{\gamma H_0/\pi},\qquad \Prb(A\not\equiv0)=a\le d_p:=p+\eta.
\end{equation}
\newpage
\section{What ideal calibration would recover}\label{ideal}
Without optical drift the same shear is an instructive positive control. Compare \emph{all} compatible smooth diffusions, not just shears. Suppose the arithmetic mean $D=\E_\pi M_{xx}$ and rate $\alpha>0$ of a passive exponential lag are independently known. The unordered pair of angles at the endpoints gives the real harmonics $C_k=\E\cos(k\Delta x)$ even when the elapsed time itself is discarded. This is a population experiment, not a finite-error pixel measurement.
\begin{thm}[Sharp ideal floor for shear data]\label{th:ideal}
Put $q_k=\alpha+Dk^2$. Every compatible completion has
\[
 \Sigma\ge F_k:=q_k-q_k^2C_k/\alpha .
\]
If the data come from \eqref{shear}, or an independent-noise constant-$D$ shear with a smooth bounded stationary reversible latent driver, the infimum of $\Sigma$ over the compatible class is $\lim_{k\to\infty}F_k=\E b^2/D$. The generator need not be identified.
\end{thm}
\begin{proof}
In $L^2(\pi)$ write $L=-S+A$, $S\ge0$ symmetric, $A=v\cdot\nabla$ skew, and $Q=\alpha+S$. Set $H=\operatorname{sym}(Q-A)^{-1}$. Factoring by $Q^{1/2}$ and taking the symmetric part of the resolvent of the skew operator gives $H^{-1}=Q+A^*Q^{-1}A$ in quadratic forms. Indeed, for $K=Q^{-1/2}AQ^{-1/2}$ one has $\operatorname{sym}(1-K)^{-1}=(1-K^2)^{-1}$. Smooth coefficients on a compact elliptic space justify the form identity by density. Quadratic duality gives, for smooth $f,g$,
\[
 2\Re\langle f,g\rangle-\langle g,Hg\rangle-\langle f,Qf\rangle
 \le \langle Af,Q^{-1}Af\rangle\le\int |f|^2 v^\top M^{-1}v\,d\pi .
\]
For the last bound maximize $2\Re\langle h,Af\rangle-\langle h,Qh\rangle$ in $h$; move $A$ onto $h$ and complete the square against its Dirichlet energy. For $f=e^{ikx}$, $g=q_kf$, the energy $\langle f,Qf\rangle=q_k$ uses \emph{only the mean} $D$. The exponential resolvent gives $\langle f,Hf\rangle=C_k/\alpha$.

For the generating shear let $J_t=\int_0^t b(z_s)ds$. Independence of the thermal noise gives
\[
 F_k=q_k^2\int_0^\infty e^{-q_k t}\{1-\E\cos(kJ_t)\}\,dt.
\]
At $t=y/q_k$, $J_t/t\to b(z_0)$ in $L^2$, and $k t\to0$ at fixed $y$. Therefore $q_k[1-\E\cos(kJ_{y/q_k})]\to y^2\E b^2/(2D)$, dominated by $y^2\Vert b\Vert_\infty^2/(2D)$. Integrate against $e^{-y}dy$. This gives equality in the limit, and the generating shear itself attains the floor.
\end{proof}
The ideal inverse explains why an exactly time-symmetric position record can contain physical information. It does \emph{not} exclude $G$ with unknown additive optical motion: its Brownian sample is not the clean process to which the measured harmonics belong. Arbitrarily large $k$ and exact $C_k$ are not free on a noisy instrument. We next replace the clean harmonic experiment, rather than treating its inputs as free side information. Appendix~\ref{app:two} gives the related two-harmonic population geometry.
\newpage
\section{The six exposures and the entropy witness}\label{sec:tag}
For a continuous angle path on a connected interval $I$ define
\[
 E_I(x)=\left[|I|^{-1}\int_I\widetilde x(s)\,ds\right]_{2\pi}.
\]
Any continuous real lift exists and any two differ on $I$ by a constant multiple of $2\pi$. Thus $E_I$ is well defined and additive, including through windings. It is \emph{not} the angle of a vector centroid: a path spending three quarters of the exposure near 0 and the rest near $\pi/2$ gives limiting answers $\pi/8$ and $\arctan(1/3)$ respectively. Smoothly join the plateaux over vanishingly short times to keep the discrepancy for continuous paths.

On each flank use outward time $s\in[0,T]$, and read $[0,h]$, $[t-h,t]$, $[T-h,T]$, with $0<h<t/2$ and $t<T-h$. The past flank is traversed backward from the common center. Its near-center shutter and the future near-center shutter are \emph{different}. Let $d_j^\pm$ be the far-minus-near shutter phase on either outward flank, $j=t,T$. Set
\[
 \ell=-d_T^-,\quad r=d_T^+,\qquad u=d_t^+,\quad v'=d_t^- .
\]
Long tags are chronological; short increments are outward. Let $a(x)$ be the sign of the principal angle for magnitude $\ge a_0$ and zero otherwise; fix a tie rule. Write $F(x)=\arcsin(\sin x)$, choose scale $D_*>0$ and clipping height $M_*>0$, and put
\[
 H(k,x)=\clip(kF(x)/D_*,-M_*,M_*),\quad g=e^H-1,\quad
 \Delta=e^{M_*}-e^{-M_*}.
\]
With $P=a(\ell)$, $J=a(r)$ score the true film by
\begin{equation}\label{W}
 W=H(P,u)-g(J,v')-\Delta\ind_{P\ne J}.
\end{equation}
\begin{lem}[Cross-flank witness]\label{lw}
For every sample in the declared class, $\E W\le t\Sigma$. No detector law, high/low sector label or visible reversal asymmetry is used in this inequality.
\end{lem}
\begin{proof}
Given the full central state, the two outward paths are independent, with forward and reversed kernels respectively. Attach an independent draw of the past-tag law at that state to the forward short path, or attach it by the identical kernel to the reversed short path. Process down to (tag, short increment). The first law, $P_1$, is genuine; the second, $Q_1$, is synthetic. Their relative entropy is at most $t\Sigma$ by contraction (retain the central state before applying the kernel). The tangent variational inequality gives $\KL(P_1\Vert Q_1)\ge\E_{P_1}H-\E_{Q_1}(e^H-1)$. Conditional on center, sample the actual joint pair of long tags and an independent additional reversed short path. Combining its short increment with the future tag gives the genuine reverse-flank comparison in \eqref{W}; combining with the past tag gives $Q_1$. They differ by at most $\Delta$ on tag disagreement and agree otherwise. Subtract this debit. The cost is $t\Sigma$, not $(t-h)\Sigma$: all the short data require the path up to $t$.
\end{proof}
The proof deliberately does not compare the two halves of the scalar movie by KL. That number can vanish. A tag spanning both flanks, or duplicating the same selected tag on both sides, would destroy the conditional comparison.
\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(360,42)
\put(4,20){\line(1,0){352}}\put(180,13){\line(0,1){19}}
\color{ink}\put(5,18){\rule{16pt}{4pt}}\put(106,18){\rule{16pt}{4pt}}
\put(163,18){\rule{16pt}{4pt}}\put(181,18){\rule{16pt}{4pt}}
\put(238,18){\rule{16pt}{4pt}}\put(339,18){\rule{16pt}{4pt}}
\put(70,31){\makebox(40,7){\footnotesize past flank}}
\put(250,31){\makebox(44,7){\footnotesize future flank}}
\color{black}\put(0,4){\makebox(26,9){\footnotesize $-T$}}\put(101,4){\makebox(26,9){\footnotesize $-t$}}
\put(171,2){\makebox(18,9){\footnotesize $0$}}\put(233,4){\makebox(26,9){\footnotesize $t$}}\put(334,4){\makebox(26,9){\footnotesize $T$}}
\end{picture}\\[-2pt]{\footnotesize Six equal-duration shutters, shown schematically; the two center exposures meet but do not overlap.}
\end{center}
\newpage
\section{Learning one joint error probability}\label{sec:coverage}
Fix an angular error box $B$ of radii $(b_L,b_L,b_S,b_S)$ for $(\ell,r,u,v')$. Errors may arise after the exposures or from additive continuous motion before the lift encoder. Let $Y$ be the noisy displacement vector and $X$ the true vector. Write $f_{\rm live}=\Prb(Y-X\notin B)$ and $f_{\rm blank}$ for the probability that any of the four errors on an independent immobilized, optically matched reference escapes its tolerance. The transfer condition is $f_{\rm live}\le f_{\rm blank}$. Equal joint error laws suffice, and the four errors may be dependent. Motion blur, defocus and correlations between tracking errors can change the joint escape rate on moving specimens even with the same camera settings.

Take $S(Y)=\inf_{z\in Y+B} W(z)$. At a tag discontinuity including both adjacent values makes the bound conservative. Enumerate the two sets of possible long tags, and for each pair minimize the first short term and maximize its own second exponential term, applying that pair's mismatch debit. Endpoints and turning points of $F$ suffice for the short intervals. This rectangular relaxation need not assume every candidate error vector is attainable. Put
\[
 K=M_*+e^{M_*}-1+\Delta,\qquad R=2M_*+2\Delta.
\]
Both $S,W$ lie in $[-K,-K+R]$. On the good event $S(Y)\le W(X)$; on an escape the excess is at most $R$. Lemma~\ref{lw} therefore yields the population inequality
\begin{equation}\label{pop}
 t\Sigma\ge \E S(Y)-Rf_{\rm blank} .
\end{equation}
No live film is thrown away. Ignoring the common center or using only the tag recorded by a noisy instrument would not prove \eqref{pop}.

\begin{thm}[Paid lower confidence endpoint]\label{th:coverage}
Assume $f_{\rm live}\le f_{\rm blank}$. Choose $k$ independent blank films, $n$ independent live films, risks $\alpha_c,\alpha_v>0$ with sum below one, and $0<\lambda<1/K$, all before validation. Return zero on any failed blank. Otherwise set
\[
 f_U=1-\alpha_c^{1/k},\quad
 V_n=\frac{\sum_{i=1}^n\log(1+\lambda S_i)-\log(1/\alpha_v)}{n\lambda},
 \qquad L_0=\max\{0,(V_n-Rf_U)/t\}.
\]
Run this identical rule on a separate equilibrium sample with the same optics and corresponding error transfer, yielding $L_{\rm eq}$. The blanks may be shared. The reported endpoint on a passing blank batch is $L=L_0\ind_{\{L_{\rm eq}=0\}}$. In this class $\Prb(L>\Sigma)\le\alpha_c+\alpha_v$.
\end{thm}
\begin{proof}
If $f_{\rm blank}>f_U$ the probability of no blank failures is $(1-f_{\rm blank})^k\le\alpha_c$. For genuine iid scores $\mu=\E S$, the nonnegative product $\big[\prod_i(1+\lambda S_i)\big]/(1+\lambda\mu)^n$ has mean one. Markov's inequality and $\log(1+\lambda\mu)\le\lambda\mu$ imply $V_n\le\mu$ except with probability $\alpha_v$. Union with blank error and use \eqref{pop}. The veto can only lower the answer. No independence between the two reported endpoints is required.
\end{proof}
The moving equilibrium control can flag tracking artifacts that drive its endpoint above zero, for example a directional bias that raises the witness score. Passing the veto does not establish transfer to the target. Extra unbiased localization noise can raise the escape rate while leaving the equilibrium endpoint at zero. The target coverage proof uses target-to-blank transfer and also holds before the veto. Bounding the false veto in a power calculation uses the corresponding transfer premise for the equilibrium control. A zero result includes abstention and is not an equilibrium diagnosis.
\newpage
\section{Two independent lower bounds on preparations}\label{sec:bills}
Consider a decision with probability at least $1-\beta$ under $H$ and at most $\alpha$ under each of $G,N$, with gap $g=1-\alpha-\beta>0$. A lower endpoint reaching a positive threshold on $H$ with this power, while covering the two equilibrium samples, supplies such a decision. Types of fresh preparations can be selected adaptively from past data. A film has fixed horizon $H_0$ even if fully observed. Devices revealing the true sample trajectory, hidden selector, or detector increments separately are excluded.

\begin{prop}[Linear bills and a linked reference]\label{linear}
With the models of Section~\ref{sec:ambiguity}, the expected reference and target counts under $H$ are each at least $g/d_p$. With fresh Haar-uniform angular registration per film, the reference count can charge only films linked at a second distinct time or exposure.
\end{prop}
\begin{proof}
Couple one fresh $H$ and $G$ reference by making all inputs, including the known fiducial path, identical apart from the added drive. The chance it can differ is at most $a$ by \eqref{eta}; their targets have identical laws. Against $N$ only a target can differ and costs at most $a$. Couple prefixes until the first difference. For common histories the next relevant draw costs probability at most $a$, so total discrepancy is bounded by $a$ times the expected number of such purchases under $H$. Truncate and pass to the limit for a.s.-terminating schemes. The gap gives the bounds. Revealing independent known reference motion can only help: subtract it to recover the noisy blank.

One absolute frame on a reference with unknown independent Haar origin is exactly uniform in both models. Condition on all increments and on the first exposure choice; a translation of the origin aligns the two first phases without revealing those increments. Co-timed replicates with independent post-read errors reveal at most a Haar phase and independent error contrasts (one may supply the common Haar phase as a genie). Given that phase, a simulator draws the relative path at its first later distinct exposure and retains it if the film is revisited. It can therefore postpone the discrepancy charge until linking, even under selective continuation. Two different exposure functionals at the same nominal time need not be identical.
\end{proof}

\lead{Fixed Brownian positioning} For a different experiment let the baseline contain a per-film independent Brownian angular positioning error, diffusivity $\kappa_o>0$, plus fresh independent uniform registration. Fix thermal $D>0$. The target baseline variance rate is $2\kappa_t=2(D+\kappa_o)$, the blank's is $2\kappa_o$. Keep $w=O(p^2),\gamma=O(p^4)$; $d_p=p+O(p^2)$. Define $B_\kappa=\exp(H_0/(2\kappa))-1$.
\begin{thm}[Fixed-floor information cost]\label{quad}
For sufficiently small $p$ with $d_p<1$, even granting full continuous noisy film increments,
\begin{equation}\label{bill}
 \E_H N_{\rm ref}\ge\frac{2g^2(1-d_p)}{d_p^2 B_{\kappa_o}},\qquad
 \E_H N_{\rm target}\ge\frac{2g^2}{d_p^2 B_{\kappa_t}} .
\end{equation}
These lower bounds coexist with Proposition~\ref{linear}; neither arm can be replaced by unbounded access to the other.
\end{thm}
\newpage
\begin{proof}[Proof of Theorem~\ref{quad}]
Let $Q_\kappa$ denote a real Brownian increment path with variance rate $2\kappa$ and $P_\kappa$ its shift by the independent drive. Granting the full lift and independent first registration is more informative than a wrapped film. With $a=\Prb(A\not\equiv0)$, $P_\kappa=(1-a)Q_\kappa+a R_\kappa$. Conditional on an active selector, $b(s)$ is deterministic and $|b|\le1$. Its likelihood ratio is
\[
 L_b=\exp\!\left[\frac1{2\kappa}\int b\,dX-\frac1{4\kappa}\int b^2ds\right],
 \qquad \E_{Q_\kappa}L_b^2=\exp\!\left(\frac1{2\kappa}\int b^2ds\right).
\]
The identity follows by the Gaussian exponential formula for a deterministic integrand. Mixing by Jensen gives $\chi^2(R_\kappa\Vert Q_\kappa)\le B_\kappa$. If $r=dR_\kappa/dQ_\kappa$ and $s=1+a(r-1)$, then $s\ge1-a$ and
\[
 \KL(P_\kappa\Vert Q_\kappa)\le \E_Q(s-1)^2\le a^2B_\kappa,\qquad
 \KL(Q_\kappa\Vert P_\kappa)\le\E_Q[(s-1)^2/s]\le a^2B_\kappa/(1-a).
\]
The reverse direction is essential: the reference under $H$ is the unshifted one. On fresh independent purchases the chain rule charges only the relevant type under $H$. A simulator can buy the entire noisy increment path once, retain it, and answer all subsequent requests from it and common randomness; adaptive read times within the bounded window give no extra information. The Haar argument permits delayed purchase on a singleton reference. For bounded prefixes the identity follows by iterated conditioning (decision kernels have zero cost); take increasing prefixes, with probability of an unfinished terminating run tending to zero and expected charges converging monotonically. Data processing to the final decision and Pinsker give $2g^2$ as a lower bound on transcript KL. Combine and use $a\le d_p$.
\end{proof}

\subsection*{Two finite exposures match the order on the three named models}
Choose $0<h<j/2$, $j\le H_0$, $k_*=1-\cos(j-h)>0$. Compare uniform lift exposures on $[0,h]$ and $[j-h,j]$. The mean cosine of their difference in an undriven film is $B_i^0=\exp[-\kappa_i(j-4h/3)]$, $i=R,T$ ($\kappa_R=\kappa_o$); the kernel is derived below. Under the drive it is $B_i^0(1-pk_*+\epsilon)$, $|\epsilon|\le2\eta$: the independent thermal factor multiplies the drive harmonic, and replacing the actual drive by its frozen copy costs at most two on a failed window. For small $p$, $2\eta\le pk_*/4$. Declare $H$ only if the target mean cosine is below $B_T^0(1-pk_*/2)$ and the blank mean cosine is above $B_R^0(1-pk_*/2)$. The error per distinguishing arm is at most $\exp[-n_i(B_i^0pk_*/4)^2/2]$ by Hoeffding on $[-1,1]$. At fixed positive floors this yields both $O(p^{-2})$ uppers. Against $G$ the blank gate rejects; against $N$ the target gate rejects.

If $\kappa_o=0$ with no other positional noise except registration, a blank is exactly motionless in $H,N$; in $G$ it moves with probability at least $p-\eta$. Veto on any moving blank: $k=O(1/p)$ linked blanks suffice since $(1-p+\eta)^k$ decays geometrically. Thermal target noise still demands $\Theta(p^{-2})$ targets by the target portion of \eqref{bill} with $\kappa_t=D$. Exact zero testing and known baseline harmonics are features of these restricted tests, not general calibrated entropy endpoints.
\newpage
\section{Six finite shutters at a worked operating point}\label{point}
The worked power bound assumes $f_{\rm live}\le f_{\rm blank}$ for the target and the corresponding inequality for the moving equilibrium control. For power only, specify the high sample by \eqref{shear} and add a fresh independent Haar offset and a per-film centered normal slope (SD $\sigma_G$) before the lift encoder, then independent centered Gaussian shot errors (SD $\sigma_e$) at each frame. These are the additive error laws of the design, without the fixed Brownian positioning floor. In this model the matched blank shares the joint optical error law of both moving arms. Using the same camera does not establish that match in a measurement, where motion-dependent tracking errors can change the escape rate (Section~\ref{sec:coverage}). The design is
\begin{align*}
 p&=.10,\quad t=D=D_*=.015,\quad T=2\pi/3,\quad h=t/8,\quad w=3\cdot10^{-6},\quad\gamma=2\cdot10^{-12},\\
 a_0&=\pi/3,\quad M_*=1.6,\quad b_L=.055,\quad b_S=.00075,\quad\sigma_G=.004,\quad\sigma_e=.00008.
\end{align*}
In a frozen outward flank with drift $b$, the difference between the two lift means at times $0,j$ is a stochastic integral with weight $k_j(s)$: it rises as $s/h$ on $[0,h]$, equals one on $[h,j-h]$ and falls as $(j-s)/h$ on $[j-h,j]$, zero elsewhere. Integrating this weight gives $j-h$ for the drift, and integrating its square gives $j-4h/3$ for the Brownian variance divided by $2D$. On the numerical design $t\le T-h$,
$\int k_t k_T=t-7h/6$. Opposite frozen thermal flanks are independent, but the long and short observations on a flank are not. Mobility of a moving specimen cannot be calibrated away as static-reference error.

Let $Q(x)=\Prb(N(0,1)>x)$ and $e_j^2=[\sigma_G(j-h)]^2+2\sigma_e^2$. For both longs and both shorts on the blank, the union bound, also valid after wrapping, gives
\[
 f_{\rm blank}\le f_*:=4Q(b_L/e_T)+4Q(b_S/e_t).
\]
On an optically good record the robust score searches within \emph{twice} these tolerances of truth. Under frozen drift the corresponding long tags are all correct, and the short triangular wave is on its linear branch, except on a union of probability at most
\[
 q_L=4Q\!\left(\frac{\pi/3-h-2b_L}{\sqrt{2D(T-4h/3)}}\right),\qquad
 q_S=4Q\!\left(\frac{\pi/2-(t-h)-2b_S}{\sqrt{2D(t-4h/3)}}\right).
\]
Here the closest tag boundary is the lower gate of the active state; its $\pi$ cut is further away. Charge all failures by $\xi=\eta+f_*+q_L+q_S$. Never condition the working Gaussian model on a guard having passed.

On the unfiltered frozen active records let $U,V$ be the independent sign-adjusted, scaled short increments. They are normal of means $m,-m$, $m=(t-h)/D$, and common variance $s^2=2(t-4h/3)/D$. Set $c=2b_S/D=.1$, $C(x)=\clip(x,-M_*,M_*)$, $Z=C(U)-e^{C(V)}+1$. On good inactive films $S=0$; on good active films $S\ge C(U-c)-e^{C(V+c)}+1$ and $|S-Z|\le c(1+e^{M_*})$. Integrating \emph{before} removing any failures gives
\begin{align}
 \E S &\ge pJ-R\xi, &J&=\E C(U-c)-\E e^{C(V+c)}+1,\label{mu}\\
 \E S^2 &\le p\left(\sqrt{\E Z^2}+c(1+e^{M_*})\right)^2+K^2\xi .&&\label{nu}
\end{align}
The second bound uses the $L^2$ triangle inequality on the unrestricted frozen active law, not independent selected tags. Appendix~\ref{app:calc} gives the elementary integrals.
\newpage
\subsection*{Power, budget and a negative equipment control}
Take $k=20{,}000$ blanks and $n=300{,}000$ films on \emph{each} moving arm; $\alpha_c=\alpha_v=.025,\lambda=.007,\tau=.145$. Equations \eqref{mu}--\eqref{nu} give $J>.64911$, $\mu=\E S>.0594795$, $\nu=\E S^2<.543462$, $f_*<3.738\cdot10^{-9}$. For $d=1-\lambda K>0$ and $X=\log(1+\lambda S)/\lambda$, Taylor's theorem gives $\E X\ge\mu-\lambda\nu/(2d^2)$; the Lipschitz bound gives $\Var X\le\nu/d^2$ and range $\le R/d$. The iid one-sided Bernstein inequality, inverted conservatively, gives except on probability $\tau$,
\begin{align}
 V_n-Rf_U \ \ge\ &\mu-Rf_U-\frac{\lambda\nu}{2d^2}-\frac{\log(1/\alpha_v)}{n\lambda}\nonumber\\
 &-\sqrt{\frac{2\nu\log(1/\tau)}{nd^2}}-\frac{2R\log(1/\tau)}{3nd}
 \ >\ .0502615 > t\,p/(2D).\label{bern}
\end{align}
The last numerical enclosure uses the unrounded moment and tail expressions. The factor two in the linear term upper-bounds the positive root of the Bernstein denominator inequality. The union of a blank abort, small target value and a false equilibrium veto costs at most $kf_*+\tau+.05$. The last term is Theorem~\ref{th:coverage} at $\Sigma_N=0$. Thus
\[
 \boxed{\Prb_H\{L\ge 10/3\}>.8049252,\qquad
 6.66506< \Sigma_H\le 6.66667.}
\]
The threshold $p/(2D)$ is \emph{at least} half of the actual rate. This model-conditional probability includes all abstentions. Appendix~\ref{app:calc} distinguishes the analytic Bernstein probability argument from the Lean arithmetic check of its expression and the separate Lean live-arm probability bound at $0.05035$. The checked joint result uses finite alphabets.

\begin{center}\small
\begin{tabular}{@{}lrr@{}}\toprule
 & Five instantaneous positions & Six lift shutters\\\midrule
Near-center measurements & One shared & Two flank-specific\\
Blank / live / equilibrium & 20k / 200k / 200k & 20k / 300k / 300k\\
Readouts & 2,100,000 & 3,720,000\\
Serial span ($2T$ per preparation) & 1,759,291.89 & 2,597,049.93\\
Integration time & Idealized zero & 6,975\\
Size / power lower bound & .05 / .8048088 & .05 / .8049252\\\bottomrule
\end{tabular}\end{center}
The first column is a different measurement contract: $h=0$, $\lambda=.006$ and one measured center shared by both flanks. Its separate arithmetic is supplied in the numerical supplement; no independence of center errors is needed. Neither price includes reset time, photons or internal phase tracking. The selector's first relaxation time $1/(4\pi^2\gamma)$ is about $1.27\times10^{10}$ time units: equilibrating consecutive clips by waiting is not what the table prices.

At ring \emph{radius} $10\,\mu\mathrm m$, the favorable shot SD is $0.8$ nm along the arc. Quadruple only $\sigma_e$, leaving everything else fixed. With $e'_t$ computed at this new noise level, even one marginal short difference escapes with probability at least $2Q(b_S/e'_t)-2Q((\pi-b_S)/e'_t)>.09971$. The second term handles wrapping. The probability that all blanks pass is then below $10^{-912}$. This falsifies a hardware-insensitive interpretation of this design, not every possible calibration procedure.
\begin{center}
\includegraphics[width=.78\linewidth,height=1.32in]{blank_plot.pdf}\\[-2pt]
{\footnotesize One short marginal alone gives this upper bound on passing all 20,000 blanks; all gates stay fixed.}
\end{center}
\newpage
\section{Shrinking noise is a different experiment}\label{shrink}
In the six-shutter design keep $T,M_*,a_0,b_L$ fixed. For $p\le.1$ let $L_p=1+\log(.1/p)$ and choose
\begin{align*}
 D=t=D_*&=.015/L_p, &h&=t/8,& b_S&=.05D,\\
 \sigma_G&=.004/\sqrt{L_p},&\sigma_e&=.00008(D/.015)/\sqrt{L_p},\\
 w&=3\cdot10^{-6}(p/.1)^2,&\gamma&=2\cdot10^{-12}(p/.1)^4 .
\end{align*}
\begin{thm}[Matching preparation orders for an honest certificate]
At fixed size and miss probabilities $\alpha,\beta>0$ with $\alpha+\beta<1$, an endpoint of Theorem~\ref{th:coverage} reaches $p/(2D)$ on this high family with probability $\ge1-\beta$ for all sufficiently small $p$, with $\Theta(1/p)$ targets and $\Theta(1/p)$ references, including a same-optics equilibrium veto. Both orders are necessary for that success against the two equilibrium opponents. Coverage remains uniform over the stationary diffusion and error-transfer class.
\end{thm}
\begin{proof}
The two active short laws keep $m=7/8$, $s^2=5/3$, $c=.1$. Thus $J>.64911$ stays fixed. The optical and long-tag tail arguments grow at least as $a\sqrt{L_p}$ with $a^2/2>1$: for the long thermal gate one may take $a=(\pi/3-.015/8-.11)/\sqrt{.03T}>3.7$; for shot and slope use the one-film upper bounds on the two SDs from Section~\ref{point} times $1/\sqrt{L_p}$ (and scale the short SD by the extra $1/L_p$). The short branch gate grows faster. Hence $f_*,q_L,q_S=o(p)$ and $\eta=O(p^2)$. It follows that $\mu\ge(.64911-o(1))p$, $\nu=O(p)$. Choose a small fixed $\lambda$ so the Taylor loss in \eqref{bern} uses less than one third of the margin above $.5p$. With $k=\lceil C_R/p\rceil$ and $n=\lceil C_T/p\rceil$ choose the constants large enough for the calibration, logarithmic and square-root losses to fit inside the remaining margin. Indeed $Rf_U\le R\log(1/\alpha_c)/k$, and $kf_*\to0$. Choose the veto size $\alpha_c+\alpha_v\le\min(\alpha,\beta/4)$ and $\tau\le\beta/4$. The union bound then establishes power, including every gate. The two lower orders are Proposition~\ref{linear}, with $d_p=p+O(p^2)$.
\end{proof}
The design parameter $p$ selects the sensitivity for which one plans the study; knowledge of the true duty cycle is not needed for coverage. Fixed equipment is not approached along this sequence. Conversely, the constants in \eqref{bill} may be extremely small at low positive $\kappa$: the lower bound describes a limiting order, not the crossover on a given camera. There is no interpolation theorem for arbitrary $\kappa(p)$.

\lead{What would test the assumptions} First compare blank excursions across depth, brightness and tracking response; a variance alone does not validate the joint-error transfer. Measure whether the encoder returns a lifted phase average, rather than the direction of the mean fluorescence. Test the same optics on a physically known equilibrium specimen. Demonstrate independent stationary starts or explicitly price the dependence. Simultaneous colocated referencing, a detector sharing drift across preparations, or increasing the observation horizon as rarity increases all change the experiment and may defeat these lower bounds.
\newpage
\section{Relation to existing work and to sequential reading}\label{discussion}
The entropy convention in Section~\ref{sec:ambiguity} follows the trajectory formulation of stochastic thermodynamics \cite{seifert}. Thermodynamic uncertainty relations constrain dissipation from current fluctuations \cite{barato}, while waiting-time methods can reveal dissipation without observable currents \cite{martinez}. Martingale methods also relate entropy production to fluctuation and stopping-time bounds \cite{neri}. Our confidence calculation uses a product formed from the measured witness scores on independent films.

Dechant, Garnier-Brun and Sasa \cite{dechant} bound entropy using time-symmetric fluctuations, even in a projected system without a visible arrow. Ehrich \cite{ehrich} minimizes hidden dissipation over compatible masked networks; Skinner and Dunkel \cite{skinner} use waiting-time information. Dobrynin and Stroujkova \cite{dobrynin} find two-statistic constraints for reversible binary sensors; Petkov \cite{petkov} gives mirrored-matrix realizability obstructions and nonlinear deletion-deficit bounds for reciprocal chains. Neither the possibility of inference nor a general claim to sharpness from time-symmetric statistics starts here. The sample--detector ambiguity concerns a different inverse class: two physically opposed assignments have \emph{the same entire target law}. What distinguishes them is paid, matched information from a second specimen class.

Berglund \cite{berglund} derives shutter blur and increment correlations. Gingrich et al.\ \cite{gingrich} distinguish inference from a noisy proxy from reconstruction of the latent signal; their Gaussian localization example already exhibits resolution-dependent loss. Independent error samples for deconvolution were analyzed by Johannes \cite{johannes}. Huhle et al.\ \cite{huhle} physically remove common-mode drift with simultaneous fiducials, not independent reference films. These precedents explain why neither reference tracking nor motion blur is the claim. Likewise the quadratic divergence of a dominated sparse mixture is classical \cite{cai}. Here it applies in opposite KL directions on two different physical arms, even for a full bounded-time continuous observation.

\lead{Raw reads and fresh preparations} A sequential experiment with a calibrated detector can charge each additional localization within a specimen's single preparation. Here each bill counts fresh independent starts, one for linked references and one for moving targets. The preparation lower bounds allow access to the entire bounded-length film within a purchased start. Lee and Valiant \cite{lee} study adaptive reads for aggregate coin-mixture estimation. Agarwal et al.\ \cite{agarwal} study fixed-round queries for identifying top coins. Those results concern read budgets in their respective models. Our bounds concern how many independent films must be purchased on each physical arm when detector displacement is unknown.
\newpage
\appendix
\section{Finite-shutter arithmetic and formal boundaries}\label{app:calc}
For $X\sim N(x,s^2)$ write $a=(-M_*-x)/s$, $b=(M_*-x)/s$, $P=\Phi(b)-\Phi(a)$. On splitting at the clipping points, integration by parts and completing the square give
\begin{align*}
 \E C(X)&=-M_*\Phi(a)+xP+s[\phi(a)-\phi(b)]+M_*Q(b),\\
 \E C(X)^2&=M_*^2[\Phi(a)+Q(b)]+(x^2+s^2)P+2xs[\phi(a)-\phi(b)]\\
 &\hspace{1.5em}+s^2[a\phi(a)-b\phi(b)],\\
 \E e^{kC(X)}&=e^{-kM_*}\Phi(a)+e^{kx+k^2s^2/2}[\Phi(b-ks)-\Phi(a-ks)]+e^{kM_*}Q(b).
\end{align*}
For independent frozen active flanks,
\[
 \E Z^2=\E C(U)^2-2\E C(U)(\E e^{C(V)}-1)+\E e^{2C(V)}-2\E e^{C(V)}+1.
\]
The numerical supplement evaluates these expressions with 80-decimal interval arithmetic. For $|x|\le12$ integrate the exponential power series for the normal density with its Lagrange remainder; outside that range bound the Gaussian tail by $\phi(|x|)/|x|$. The unrounded bound in \eqref{bern} is enclosed in $(.0502615645,.0502615646)$; that for power in $(.8049252541,.8049252542)$. These are conservative one-sided analytical bounds, not estimates of the actual probability. In the instantaneous version $m=1,s^2=2$; the looser second-moment bound uses $(a-b)^2\le 2(a^2+b^2)$ and on good active films $g^2\le(1-e^{-M_*})^2+[e^{C(V+c)}-1]_+^2$. This yields $\mu>.0658840$, $\nu<.898672$, numerator $>.0528768$ at its own $n,\lambda$.

\lead{What the formal supplement proves} The finite-law proofs give the synthetic-tag debit, error-box transfer algebra, iid capital coverage, exact blank gate, finite-alphabet adaptive entropy bills with constant $2g^2$, delayed purchase for finite-group Haar masking, the named-model harmonic tests, and the mixed exact-zero test. Limit statements about protocols require convergence of decisions and expected bills. A continuous-path lift shutter, its additivity, physical-time affine-kernel integrals and reflection are formalized. The endpoint coverage declaration \texttt{endpoint\_coverage} uses finite alphabets with the transfer and witness bounds as inputs. The joint declaration \texttt{paid\_joint\_success} also uses finite alphabets and assumes the indicated score moments, blank-tail bound and veto size. The Gaussian tail lemma separately bounds the sum of the indicated normal displacement tails by $4\cdot10^{-9}$, which supplies a numerical input for the blank union.

Section~\ref{point} proves the probability step in \eqref{bern} analytically. In Lean, \texttt{BernsteinPrice} bounds the deterministic expression in \eqref{bern} below by $.05025$ given $\mu\ge.0594795$ and $0\le\nu\le.543462$. The formal probability calculation instead uses
\[
 (1+x)^{-1}=1-x+x^2/(1+x)
\]
and Markov on the iid product to bound live failure by $.145$ at numerator $.05035$. The declaration \texttt{continuous\_paid\_live} proves this live-arm bound for product probability measures on measurable spaces under its integrability, moment and score-floor hypotheses. The separate finite-alphabet joint theorem gives success $>.80492$ including the blank gate and veto. The measurable-space live-arm bound leaves the full continuous joint endpoint outside the checked scope.

\lead{What remains analytical or physical} The diffusion entropy identity, smooth-shear construction, pathwise likelihood shifts, stochastic integration, Gaussian clipping moments, tag/selector failure bounds and physical-to-score moment transfer are not Lean theorems in the supplement. Nor is the all-model laboratory transfer premise. The formal source does not establish that a microscope performs this encoder, that stationary starts are affordable, or that the latent entropy rate equals calorimetric heat.
\newpage
\section{What two clean harmonics price}\label{app:two}
The sharp inverse in Theorem~\ref{th:ideal} uses arbitrarily many spatial modes. Here is the population optimization when only two are supplied. It clarifies how a sharp clean result can coexist with a complete target-only ambiguity on the noisy channel. Measure time in clock units $1/\alpha$, put $m=D/\alpha$, $\sigma=\Sigma/\alpha$, and take the lag to be independent exponential with mean one. Consider $C_1=(1+m)^{-1}$ and $(1-C_2)/m\to r\in(0,4)$ as $m\downarrow0$.

For $0<l\le\pi$, $u\ge0$ define possible moment and energy vectors
\begin{equation}\label{gate}
 A_n(l,u)=u\coth u\,\frac{2(1-\cos nl)}{l^2},\qquad
 E(l,u)=4u^2/l^2 ,
\end{equation}
where $u\coth u=1$ at zero. Include a null vector $(0,0,0)$ and a Brownian one $(1,4,0)$, with the first two entries $A_1,A_2$. Let $\mathcal H(r)$ be the least mean $E$ among mixtures with mean $(A_1,A_2)=(1,r)$, taking the closed convex upper epigraph. On the stated interior slice the least compatible $\Sigma/D$ tends to $\mathcal H(r)$. This is a sharp \emph{price of two specified numbers}, not an identification of a microscopic generator.

\lead{Why every completion pays at least this much} At deterministic time $s$, let $P_0,P_+,P_-$ be stationary paths under respectively reversible reference, current and reversed current. Put $S=(P_++P_-)/2$ and $N=\tfrac12\log(dP_+/dP_-)$, $u=|N|$. Under $P_0$, $N=\tfrac12\int M^{-1}v\circ dX$ is a martingale: the Stratonovich drift is proportional to $\nabla\cdot(\pi v)=0$. If $B=\tfrac14\int v^\top M^{-1}v\,ds$, the densities $e^{\pm N-B}$ have mean one conditional on \emph{each} starting state. Consequently $\E_S[2u\tanh u]=\sigma s$. For the real lifted displacement $Z$,
\begin{equation}\label{weight}
 \E_S[Z^2\tanh(u)/u]\le 2ms
\end{equation}
with weight one at zero. To see this let $V=(N,\theta Z)$, $F_s(\theta)=\E_0 e^{-B}\cosh |V|$, and $c(x)=\sinh(x)/x$. Convexity of $q\mapsto\cosh\sqrt q$ and the chord between parallel/antiparallel vectors give $\cosh|V+W|\le\cosh|V|\cosh|W|+(V\cdot W)c(|V|)c(|W|)$. Split a path of length $2s$ at its center. Conditional on center $y$ the reversed past and future are independent copies; both $N$ and $Z$ reverse sign. Thus $F_{2s}\le\E_\pi(a_y^2-|b_y|^2)$ where $a_y=\E_{0,y}e^{-B}\cosh|V|$, $b_y=\E_{0,y}e^{-B}Vc(|V|)$. At zero $a_y=1$, $a'_y=b_y=0$ by conditional normalization and parity. At either fixed duration, bounded coefficients on the compact torus give bounded quadratic variations for the martingale parts of $N$ and $Z$ and bounded integrated drift for $Z$, uniformly in the starting state. The resulting exponential moments dominate the derivatives near $\theta=0$, including under the average over $y$. Differentiating at contact gives $F''_{2s}(0)\le 2F''_s(0)$. As $s\downarrow0$, $\E_0 Z^4=O(s^2)$ and $\E_0 Z^2=2ms+O(s^{3/2})$, while $e^{-B}c(N)\to1$ in $L^2$. Iteration on dyadic subintervals gives \eqref{weight} using $F''_s(0)=\E_0e^{-B}c(N)Z^2$.

Only now average over the independent clock. Let $l$ be the shorter endpoint distance. Push forward $l^2\tanh(u)\,dS/(2mu)$ on $l>0$. By \eqref{weight} this is a subprobability; its $A_n$ moment is exactly $(1-C_n)/m$ and its mean $E$ is at most $\sigma/m$. Add missing mass to the null vector. At bounded mean cost, $\int u^2$ is bounded, the $A_n$ are uniformly integrable, and lower semicontinuity of the energy at $l=0$ gives the limiting lower bound (at $l=u=0$ the Brownian atom costs zero).
\newpage
\lead{Why the lower problem is not just a relaxation} A smooth tilted speed cell realizes each positive-length vector in the limit. On a hidden circle of period $l$ choose positive smooth mean-one density $\rho$ concentrating to one atom of mass $l$ per period. The real lifted displacement drives the visible angle, reduced modulo $2\pi$. On the two-dimensional torus give $(x,y)$ density proportional to $\rho(y)$, mobility density and current density
\[
 \rho M=\begin{pmatrix}m'+\epsilon&m'\\m'&m'\end{pmatrix},\qquad
 \rho v=(b,b),\qquad b=2m'u/l,\qquad m'+\epsilon=m .
\]
Take $\epsilon\downarrow0$ first at fixed smooth density; positive $\epsilon$ makes the torus diffusion strictly elliptic. The entropy is $b^2/m'$. In the zero-relative-noise limit the cell generator on its lift is $(m'\partial^2+b\partial)/\rho$. For mode $n$ the unit resolvent solves $-m' f''-bf'+\rho f=\rho e^{iny}$ with twisted boundary condition $f(y+l)=e^{inl}f(y)$. The Markov bound $|f|\le1$ and the real-part energy estimate give a uniform $H^1$ bound on one period at fixed $m',b$. Thus a subsequence converges uniformly, the density terms converge against the limiting atom, and the unique limiting solution fixes all subsequences. Between atoms solve $m'f''+bf'=0$; at the atom continuity and the derivative jump $-m'[f']+lf(0)=l$ give the mode response
\[
 \left[1+\frac{2m'}{l^2}(u\coth u)(1-\cos nl)
             -i\frac{2m'u}{l^2}\sin nl\right]^{-1}.
\]
Indeed the two outgoing derivatives come from interpolating exponentially to $e^{\pm inl}f(0)$ at the adjacent atoms; at $b=0$ take their linear limits. Its real deficit divided by $m'$ tends to $A_n$; $b^2/(m')^2=E$. A reversible period-$2\pi$ cell gives the null vector and free Brownian motion gives the Brownian vector. No degenerate cell is itself an admissible completion. Choose cell smoothings and $\epsilon$ separately for each $m$ to make the normalized errors tend to zero.

To make convex weights physical, express each hidden period in the unit-circle coordinate $\widehat y=y/l$ and pad cells by reversible idle coordinates on common tori. Use a further slow selector circle with stationary uniform marginal. In strips of the required widths interpolate density, density times mobility and the divergence-free current, with zero selector flux and a positive selector mobility. Each integrated visible mobility can be kept exactly $m$ (each cell has that mean, and the interpolated density and density times mobility have the prescribed averages). Convexity of the flux quadratic over density times mobility bounds the cost by the corresponding mixture. Outside thin transitions the coupled selector is free Brownian until first hitting an interface; on a fixed horizon the affected stationary mass is $O(\mathrm{width}+\sqrt{\gamma H})$. For the exponential clock first truncate at $H$ so its tail is small compared with the requested moment error, then choose widths and selector noise. This approximates finite mixtures uniformly on compact weight disks.

For exact measured moments add an arbitrarily small correcting triangle. Use the Brownian point $(1,4)$ and two points $(4u\coth u/\pi^2,0)$ from cells with $l=\pi$. Taking $u=0$ and a sufficiently large $u$ makes their first coordinates straddle 1, so the triangle contains $(1,r)$ in its interior. Mix it with a finite near-optimal representation; choose the initial approximation error smaller than the new image-disk radius. Vary two positive triangle weights. For small $m$, $(1/(1+m),(1-C_2)/m)$ is inside their image; make the continuous smoothed response uniformly closer to the affine map than the distance from this target to its image boundary. Invariance of degree yields an exact interior root. Let the corrective weight and cost error then tend to zero. This is an interior construction, not a statement that locking $C_2=1$ is attainable at finite clock. Neither model-dependent exact steering nor the weighted displacement proof above is formalized by the finite-calibration supplement.

\newpage

\par\medskip\noindent \textbf{Lean coverage update (December 2026).} Appendix~\ref{app:two}'s sharp two-harmonic entropy price is covered by the \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-20-000014&version=1}{Palomar registration} and \href{https://github.com/LeanPool/lean-pool/pull/1452}{merged Lean Pool PR~\#1452}. Under both signed generator hypotheses, the checked result includes the path relative-entropy bound, the limiting infimum, and a smooth stationary three-torus witness realizing the prescribed late correlations exactly. The registration lists seven statements. Lean Pool lists six main results and retains the supporting torus statement in the library. The finite-shutter checks described in Appendix~\ref{app:calc} have a separate scope.
\par

\end{document}